\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Signed Monotone Decompositions for Limited-Negation Circuits and a Sharper CLIQUE Bound},
  pdfauthor={Uladzislau Artsemyeu}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\bits}{\{0,1\}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\NOT}{\mathsf{NOT}}
\newcommand{\AND}{\mathsf{AND}}
\newcommand{\OR}{\mathsf{OR}}
\newcommand{\wt}[1]{\lvert #1 \rvert}
\newcommand{\HasMargin}{\operatorname{HasMargin}}
\newcommand{\IsTest}{\operatorname{IsTest}}
\newcommand{\Packs}{\operatorname{Packs}}
\newcommand{\marginSize}{\operatorname{marginSize}}
\newcommand{\voteCost}{\operatorname{voteCost}}
\setlist{itemsep=2pt,topsep=5pt}
\begin{document}
\begin{center}
{\LARGE\bfseries Signed Monotone Decompositions for Limited-Negation\\[4pt]
Circuits and a Sharper CLIQUE Bound\par}
\vspace{12pt}
{\large Uladzislau Artsemyeu}\\[3pt]
{\small Independent researcher}
\end{center}
\begin{abstract}
We give an exact distributional characterization of De~Morgan circuits with a bounded number of $\NOT$ gates for arbitrary (not necessarily monotone) promise problems, preserving the negation budget. Every circuit of size $S$ using at most $q$ $\NOT$ gates admits a pointwise identity $\sum_{i=1}^{2^q} G_i(x) = \sum_{j=1}^{2^q - 1} T_j(x) + C(x)$, where every $G_i, T_j$ is a monotone De~Morgan circuit of size at most $S + q + 1$. Conversely, if finite sets $Y, Z \subseteq \bits^n$ satisfy $1 \le 2^q a + (2^q - 1) b$ for all distribution pairs on $Y, Z$ against size-$s$ monotone tests, then minimax duality and approximate Carath\'eodory sampling produce a nonuniform separator with exactly $q$ $\NOT$ gates and size polynomial in $n$, $s$, and $2^q$. Combining the decomposition with a finite copy-packing transfer bounds packed copies of a monotone-hard seed by $6(2^q - 1)$ for randomized circuits with pointwise success at least $2/3$. Using an explicit XOR-shifted colouring of induced matchings and a native degree-$3$ bipartite perfect-matching seed (from Anthropic's \emph{crypto-notes} note~000153), we instantiate this transfer unconditionally on \textsc{Clique} ($N = \binom{m}{2}$ edge bits) for every $k(m)$ with $k(m)/\log_2 m \to \infty$ and $k(m) \le \lceil m/2 \rceil$, including \textsc{Half-Clique}: every polynomial-size randomized circuit needs $q \ge \lfloor \log_2 N \rfloor - \lfloor \log_2 \lfloor \log_2 N \rfloor \rfloor - O_A(1)$ $\NOT$ gates, cutting the $\log\log N$ coefficient in Sheshadri~(2026) and Nunley~(2026, Theorem~4) from two to one in the binary basis with zero external Lean dependencies. We also prove polynomial-size monotone compilations on sparse and logarithmic Hamming bands. All theorems are machine-checked in Lean~4 in CSLib Frontier.
\end{abstract}

\section{Introduction}

Understanding how many negation ($\NOT$) gates are needed to compute a Boolean function with a polynomial-size circuit sits directly between monotone circuit complexity~\cite{Razborov85,AB87} and general circuit complexity. By Markov's theorem~\cite{Markov58} and Fischer's inverter~\cite{Fischer75}, every $n$-input Boolean function (and every polynomial-size circuit family) can be computed with at most $\lceil \log_2(n+1) \rceil$ $\NOT$ gates and polynomial overhead; see also Morizumi~\cite{Morizumi09} and Jukna~\cite{Jukna12}. Structural decompositions of negation-limited circuits also drive learning theory~\cite{BCOST15} and cryptography~\cite{GMOR15}.

In December 2026, several closely related advances sharpened the frontier for monotone-function negation bounds: Sheshadri~\cite{Sheshadri26} proved a square-root exponential monotone lower bound using bounded-independence sunflowers and deduced a randomized $\log_2 N - 2\log_2\log_2 N - O(1)$ negation lower bound for \textsc{Half-Clique} on $N = \binom{m}{2}$ edge bits; Nunley~\cite{Nunley26} established real-circuit, oracle-wire, and limited-negation bounds for clique functions at the same $\log_2 N - 2\log_2\log_2 N - O(1)$ threshold; Karde\c{s}~\cite{Kardes26} resolved Jukna's 2004 question by proving $\log n - O(\log\log n)$ negation lower bounds for explicit monotone families in $\mathsf{P}$ and $\mathsf{NP}$-complete classes, extending \textsc{Clique} lower bounds via monotone projections, and showing $\mathrm{Fisch}(n) - c$ upper bounds for monotone families in $\mathsf{P/poly}$; and OpenGoat Note~78~\cite{OpenGoat78} explored a rising-pair cover route for circuits with few $\NOT$ gates.

This paper develops a self-contained framework---machine-checked in Lean~4 in CSLib Frontier contributions~\#18720, \#18730, \#19329, \#19331, \#19452, \#21589, \#22091, and~\#22139~\cite{F18720,F18730,F19329,F19331,F19452,F21589,F22091,F22139}---centered on two questions:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Is there an \emph{exact} distributional characterization of separability by size-$\mathrm{poly}(n, s, 2^q)$ De~Morgan circuits with budget $q$ $\NOT$ gates, preserving $q$ with no additive loss?
\item How sharply does a linear-exponent monotone seed convert into randomized negation lower bounds across \textsc{Clique} sizes $k(m)$ with $k(m)/\log_2 m \to \infty$ and $k(m) \le \lceil m/2 \rceil$?
\end{enumerate}

\subsection{Model and Conventions}

We work in the standard De~Morgan circuit basis consisting of binary $\AND$ and $\OR$ gates, unary $\NOT$ gates, and constant gates $0, 1$, with unrestricted depth and fan-out. Input wires are free; \emph{every} gate (including constants) contributes $1$ to circuit size. (When comparing to models with free constants, two shared constant gates absorb all constant references, increasing any polynomial exponent by at most $1$ for large $N$.)

Write $\IsTest(s, f)$ if a Boolean function $f : \bits^n \to \bits$ is computed by a zero-$\NOT$ (monotone) De~Morgan circuit of size at most $s$. For $v \in \bits^m$, write $\wt{v} = \sum_i v_i$ for its Hamming weight. For a finite set $S$ and distribution $p$ on $S$, write $\alpha(p, h) = \E_{x \sim p}[h(x)]$. A \emph{randomized circuit} is a finite probability distribution $p$ over circuits $\{C_j\}_{j \in \iota}$; the size budget $s$ and $\NOT$ budget $q$ apply to \emph{every} outcome $j \in \iota$ (even outcomes with weight zero).

\subsection{Main Results}

\begin{definition}[Two-sided signed margin]\label{def:margin}
For finite sets $Y, Z \subseteq \bits^n$ and $s, q \in \N$, we say $\HasMargin(Y, Z, s, q)$ holds if for every probability distribution $p$ on $Y$, every probability distribution $r$ on $Z$, and all reals $a, b \in \R$,
\begin{align*}
  &\bigl(\forall h \in \IsTest(s),\; \alpha(p,h) - \alpha(r,h) \le a\bigr) \\
  &\quad\land\;\bigl(\forall h \in \IsTest(s),\; \alpha(r,h) - \alpha(p,h) \le b\bigr)
  \implies
  1 \le 2^q a + (2^q - 1) b.
\end{align*}
\end{definition}

Note that no monotonicity assumption is imposed on the target promise $(Y, Z)$.

\begin{theorem}[Exact signed monotone decomposition, {\cite{F19329}}]\label{thm:decomp}
Let $C$ be an $n$-input De~Morgan circuit of size $S$ using at most $q$ $\NOT$ gates, and let $s \ge S + q + 1$. Then there exist monotone circuits $G_1, \dots, G_{2^q}$ and $T_1, \dots, T_{2^q - 1}$ of size at most $s$ such that for every $x \in \bits^n$,
\[
  \sum_{i=1}^{2^q} G_i(x) = \sum_{j=1}^{2^q - 1} T_j(x) + C(x).
\]
In particular, if $C(y) = 1$ for all $y \in Y$ and $C(z) = 0$ for all $z \in Z$, then $\HasMargin(Y, Z, s, q)$ holds.
\end{theorem}

\begin{theorem}[Exact-budget converse, {\cite{F19331}}]\label{thm:converse}
Let $Y, Z \subseteq \bits^n$ be finite sets (possibly empty), let $q \in \N$, and let $s \ge 1$. If $\HasMargin(Y, Z, s, q)$ holds, then there exists a nonuniform De~Morgan circuit $C$ with \textbf{exactly} $q$ $\NOT$ gates such that $C(y) = 1$ for all $y \in Y$, $C(z) = 0$ for all $z \in Z$, and
\[
  \operatorname{size}(C) \le \marginSize(n, s, q) = 2\bigl(r s + 40(r+1)^3 + 4\bigr) + 48 M^3,
\]
where $M = 2^q$ and $r = 64(n+1) M^4$.
\end{theorem}

The size bound $\marginSize(n, s, q)$ is polynomial in $n$, $s$, and $2^q$. Thus, up to polynomial overhead in $(n, s, 2^q)$, $\HasMargin(Y, Z, s, q)$ is both necessary and sufficient for nonuniform separation with at most $q$ $\NOT$ gates. Notice how the budget $q$ is preserved with zero additive loss---not even $+1$.

\begin{definition}[Copy packing]\label{def:packs}
Let $F : \bits^n \to \bits$, $g : \bits^\ell \to \bits$, and $b \in \N$. We say $\Packs(F, b, g)$ holds if there is a monotone projection $\rho : \{0,\dots,n-1\} \to (\{0,\dots,b-1\} \times \{0,\dots,\ell-1\}) \cup \{0,1\}$ (variables may be repeated) such that for every tuple $x = (x_1,\dots,x_b) \in (\bits^\ell)^b$,
\[
  F(\rho^*(x)) = 1 \iff \exists j \in \{1,\dots,b\},\; g(x_j) = 1,
\]
where $\rho^*(x)_i = (x_j)_u$ if $\rho(i) = (j, u)$ and $\rho^*(x)_i = c$ if $\rho(i) = c \in \{0,1\}$.
\end{definition}

Define the positive vote-circuit budget
\[
  \voteCost(n, s, q) = r(s + q + 1) + 40(r+1)^3 + 6, \qquad r = 64(n+1) \cdot 2^{q+4}.
\]

\begin{theorem}[Packed copy transfer and \textup{\textsc{Clique}}, {\cite{F19452,F21589,F22091,F22139}}]\label{thm:halfclique}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Finite transfer, \texttt{not\_\allowbreak bound\_\allowbreak of\_\allowbreak packed}.)} Suppose $\Packs(F, b, g)$, $g(0) = 0$, and $\neg \IsTest(\allowbreak \voteCost(n, s, q),\allowbreak g)$. If a randomized De~Morgan circuit $\{C_j\}$ with per-outcome size at most $s$ and per-outcome $\NOT$ count at most $q$ satisfies $\Pr_j[C_j(x) = F(x)] \ge 2/3$ for every $x \in \bits^n$, then
\[
  b \le 6(2^q - 1).
\]
\item \textup{(Conditional \textup{\textsc{Clique}} transfer, \texttt{clique\_of\_seed}.)} Let $e \ge 1$, let $k : \N \to \N$ satisfy $\forall c \in \N,\, \forall^\infty m,\, c(\lfloor \log_2 m \rfloor)^e \le k(m)$ and $\forall^\infty m,\, 2k(m) \le m + 1$, and let $N = \binom{m}{2}$ be the number of edge bits of an $m$-vertex simple undirected graph. Suppose there exist a family $g_\ell : \bits^\ell \to \bits$ and constants $c \ge 1, C \in \N$ such that for all sufficiently large $\ell$:
  \begin{itemize}
  \item $\neg \IsTest(2^{\lfloor \ell/c \rfloor}, g_\ell)$, and
  \item $g_\ell$ admits a local monotone 2-CSP certificate (\texttt{LocalMonotoneCert}) on at most $(\ell+1)^e$ parts over an alphabet of size at most $C$, checking pairwise compatibility and requiring designated input bits to be $1$.
  \end{itemize}
Then for every fixed natural exponent $A \in \N$, there exists a constant $D \in \N$ such that for all sufficiently large $m$, every randomized circuit for $\textup{\textsc{Clique}}_{m, k(m)}$ with pointwise success at least $2/3$, per-outcome size at most $N^A$, and per-outcome $\NOT$ count at most $q$ satisfies
\[
  \lfloor \log_2 N \rfloor \le q + \lfloor \log_2 \lfloor \log_2 N \rfloor \rfloor + D.
\]
\item \textup{(Unconditional native \textup{\textsc{Clique}} and \textup{\textsc{Half-Clique}} bounds, \texttt{clique\_\allowbreak negations} and \texttt{halfClique\_\allowbreak negations}.)} Instantiating~\textup{(ii)} at $e = 1, C = 3$ with perfect matching on degree-$\le 3$ bipartite hosts from \texttt{degreeThree\_\allowbreak lower\_\allowbreak bound} (ported from Anthropic's \emph{crypto-notes} note~000153~\cite{CryptoNotes153} in~\cite{F21589}) yields the unconditional bound
\[
  \lfloor \log_2 N \rfloor \le q + \lfloor \log_2 \lfloor \log_2 N \rfloor \rfloor + D
\]
for every $k : \N \to \N$ with $k(m)/\log_2 m \to \infty$ and $2k(m) \le m + 1$ eventually---and in particular for \textup{\textsc{Half-Clique}} ($k(m) \in \{\lfloor m/2 \rfloor, \lceil m/2 \rceil\}$)---natively inside CSLib Frontier with zero external Lean dependencies.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:halfclique}(ii)--(iii) reduces the coefficient of the $\log\log N$ loss in the binary $\{\AND, \OR, \NOT\}$ basis from \textbf{two to one} relative to Sheshadri~\cite[Theorem~5]{Sheshadri26} (at \textsc{Half-Clique}) and Nunley~\cite[Theorem~4]{Nunley26} (across all $k(m)$ with $k(m)/\log_2 m \to \infty$ and $k(m) \le \lfloor m/2 \rfloor$). Note that Nunley~\cite[Theorem~4]{Nunley26} proves $\log_2 N - 2\log_2\log_2 N - O(1)$ in a richer model with monotone real gates of fan-in up to $C \log m$, adaptive threshold branches, and no special wires; our proof is independent of that theorem, though our colouring and per-matching control panels follow Nunley~\cite[\S13]{Nunley26}. An upper bound on $k(m)$ is necessary because at $k(m) = m$ a single $\AND$ of all edge bits decides \textsc{Clique} with zero $\NOT$ gates. (We note that Karde\c{s}~\cite{Kardes26} independently obtained $\log n - O(\log\log n)$ negation bounds for explicit monotone families in $\mathsf{P}$ and $\mathsf{NP}$-complete classes and extended \textsc{Clique} lower bounds via monotone projections; our comparison of the exact constant $1$ on $\log\log N$ is specifically against Sheshadri~\cite{Sheshadri26} and Nunley~\cite{Nunley26}.) The native matching seed in~\textup{(iii)} supersedes the earlier optional external Walsh-span instantiation via McGuire~\cite{McGuire26} (retained separately in \texttt{comparisons/\allowbreak HalfClique}).

Finally, we record a complementary monotone-compilation theorem on narrow Hamming-weight bands, proved in~\cite{F18720,F18730}. For $a \le b$ and $f : \bits^n \to \bits$, let $\operatorname{band}_{a,b}(f)(x)$ equal $0$ if $\wt{x} < a$, equal $f(x)$ if $a \le \wt{x} \le b$, and equal $1$ if $\wt{x} > b$.

\begin{theorem}[Monotone compilation on Hamming bands, {\cite{F18720,F18730}}]\label{thm:bands}
Let $C$ be an $n$-input De~Morgan circuit of size $S$ computing a monotone function $f : \bits^n \to \bits$, and let $a, d \in \N$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Sparse bands, \texttt{exists\_sparseBand}.)} Setting $B = \min(a + d, n - a)$, if $(B + 1)^d \le n$, then there is a zero-$\NOT$ circuit computing $\operatorname{band}_{a, a+d}(f)$ of size at most
\[
  n^4 \bigl(128 (n + 1)^4 + 4 S\bigr).
\]
\item \textup{(Colored logarithmic bands, \texttt{Color.exists\_coloredBand}, \texttt{Color.exists\_logBand}.)} For every $d \ge 1$, there is a zero-$\NOT$ circuit computing $\operatorname{band}_{a, a+d}(f)$ of size at most
\[
  (n + 1) \bigl(18 (\lfloor (a+d)/d \rfloor + 1)^2\bigr)^d \bigl((d + 1)(128(n+1)^4 + 4S) + 2\bigr) + 1.
\]
In particular, whenever $a + d \le \lfloor \log_2 n \rfloor$, the compiled zero-$\NOT$ circuit has polynomial size at most $(n+1) n^7 ((n+1)(128(n+1)^4 + 4S) + 2) + 1$.
\end{enumerate}
\end{theorem}

\paragraph{Relation to prior decompositions.}
Blais, Canonne, Oliveira, Servedio and Tan~\cite{BCOST15} characterized functions of bounded inversion complexity via decision lists / alternation bounds extending Markov's theorem~\cite{Markov58}. Our Theorem~\ref{thm:decomp} expresses any $q$-$\NOT$ circuit directly as a fixed-weight signed difference of $2^q$ positive and $2^q - 1$ negative monotone circuits of size $S + q + 1$, matching the exact minimax duality required for the exact-budget converse (Theorem~\ref{thm:converse}) and the randomized packing argument (Theorem~\ref{thm:halfclique}). Unlike classical alternation-based learning decompositions, Theorem~\ref{thm:converse} compiles arbitrary non-monotone promise separators using \emph{exact} $\NOT$ count $q$.

\section{Transcript-Rank Freezing and Signed Decomposition}\label{sec:decomp}

We prove Theorem~\ref{thm:decomp} by recording the inputs to all $\NOT$ gates of a circuit $C$ in topological (program) order. Let $p$ be a straight-line program of size $S$ using at most $q$ $\NOT$ gates, with gate wires indexed $w_1, \dots, w_S$. On input $x \in \bits^n$, list the Boolean values fed into the $\NOT$ gates of $p$ in program order as $(u_1(x), \dots, u_r(x)) \in \bits^r$ (where $r \le q$), and define the \emph{transcript rank}
\[
  \mathrm{rk}_p(x) = \sum_{j=1}^r 2^{r - j} u_j(x) \in \{0, \dots, 2^r - 1\}.
\]
Equivalently, inductively on program extension: for a non-$\NOT$ gate, $\mathrm{rk}$ is unchanged; for a $\NOT$ gate receiving wire $v$,
\[
  \mathrm{rk}_{p; \neg v}(x) = 2 \cdot \mathrm{rk}_p(x) + \mathrm{val}_p(x, v).
\]

For each integer $t \in \{0, \dots, 2^r - 1\}$, define the \emph{frozen} monotone program $\mathrm{frozen}(p, t)$ by replacing every $\NOT$ gate with a constant gate: at the last $\NOT$ gate, replace it by the constant $1$ if $t \equiv 0 \pmod 2$ and by $0$ if $t \equiv 1 \pmod 2$, and recursively freeze the prefix program at index $\lfloor t/2 \rfloor$. Clearly $\mathrm{frozen}(p, t)$ has zero $\NOT$ gates, size at most $S$, and satisfies the exactness property
\[
  \mathrm{val}_{\mathrm{frozen}(p, \mathrm{rk}_p(x))}(x, w) = \mathrm{val}_p(x, w)
\]
for every input $x \in \bits^n$ and every wire $w$ (by straightforward induction on the program length, since at a $\NOT$ gate $\mathrm{rk}_p(x) \bmod 2$ equals the gate's input bit, so the constant $\neg (\mathrm{rk}_p(x) \bmod 2)$ equals the $\NOT$ gate's output).

\begin{lemma}[Cut-at-rank lifting, \texttt{lift\_test}]\label{lem:lift}
For any program $p$ with $r \le q$ $\NOT$ gates, any $t \in \{0, \dots, 2^r - 1\}$, any monotone program $b$ of size $m$ containing every wire of $\mathrm{frozen}(p, t)$, and any wire $w$ of $b$, define
\[
  \mathrm{cutAt}(u, t, \beta) = [\, t < u + \beta \,] \in \bits.
\]
Then the Boolean function $x \mapsto \mathrm{cutAt}(\mathrm{rk}_p(x), t, \mathrm{val}_b(x, w))$ lies in $\IsTest(m + r)$.
\end{lemma}
\begin{proof}
We induct on $p$. When $p$ is empty, $\mathrm{rk}_p(x) = 0$ and $t = 0$, so $\mathrm{cutAt}(0, 0, \beta) = \beta$, which is already computed by wire $w$ of $b$ in size $m = m + 0$.

When the last gate of $p$ is not a $\NOT$ gate, $\mathrm{rk}$ does not change and $\mathrm{frozen}$ keeps the gate, so the induction hypothesis applies directly to the prefix program.

When the last gate is $\neg v$, let $p'$ be the prefix program and let $\beta_0 = \mathrm{val}_{p'}(x, v)$. Using the elementary peeling identity
\[
  \mathrm{cutAt}(2u + \beta_0, t, \beta)
  = \mathrm{cutAt}\!\bigl(u, \lfloor t/2 \rfloor, \mathrm{ins}_t(\beta_0, \beta)\bigr),
  \qquad
  \mathrm{ins}_t(\beta_0, \beta) = \begin{cases}
    \beta_0 \lor \beta & \text{if } t \text{ is even,} \\
    \beta_0 \land \beta & \text{if } t \text{ is odd,}
  \end{cases}
\]
which holds by checking the four cases of $(t \bmod 2, \beta_0, \beta)$:
\begin{itemize}
\item if $t = 2k$: $2k < 2u + \beta_0 + \beta \iff k < u + (\beta_0 \lor \beta)$;
\item if $t = 2k + 1$: $2k + 1 < 2u + \beta_0 + \beta \iff k < u + (\beta_0 \land \beta)$.
\end{itemize}
Because $b$ contains all wires of $\mathrm{frozen}(p, t)$, it contains a wire $i$ computing $\mathrm{val}_{\mathrm{frozen}(p', \lfloor t/2 \rfloor)}(x, v)$, which equals $\beta_0$ whenever $\mathrm{rk}_{p'}(x) = \lfloor t/2 \rfloor$. Appending the single monotone gate $\mathrm{ins}_t(i, w)$ to $b$ produces a monotone program $b'$ of size $m + 1$ containing all wires of $\mathrm{frozen}(p', \lfloor t/2 \rfloor)$. Note that $\mathrm{cutAt}(u, \lfloor t/2 \rfloor, \gamma)$ depends on $\gamma$ only when $u = \lfloor t/2 \rfloor$. Applying the induction hypothesis to $(p', \lfloor t/2 \rfloor, b')$ yields a monotone circuit of size $(m + 1) + (r - 1) = m + r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:decomp}]
Let $C$ have underlying program $p$ of size $S$ and $r \le q$ $\NOT$ gates, and output wire $w_{\mathrm{out}}$. For each $t \in \{0, \dots, 2^q - 1\}$:
\begin{itemize}
\item If $t < 2^r$, apply Lemma~\ref{lem:lift} to $b = \mathrm{frozen}(p, t)$ (size $\le S$) with output wire $w_{\mathrm{out}}$ to define $G_t(x) = [t < \mathrm{rk}_p(x) + C(x)]$ (using frozen exactness when $\mathrm{rk}_p(x) = t$). If $t \ge 2^r$, set $G_t \equiv 0$.
\item For each $t \in \{0, \dots, 2^q - 2\}$, apply Lemma~\ref{lem:lift} to $b = \mathrm{frozen}(p, t)$ augmented with constant $0$ (size $\le S + 1$) to define $T_t(x) = [t < \mathrm{rk}_p(x)]$. If $t \ge 2^r$, set $T_t \equiv 0$.
\end{itemize}
Every $G_t$ and $T_t$ is monotone of size at most $S + 1 + r \le S + q + 1 \le s$. For every $x \in \bits^n$, since $0 \le \mathrm{rk}_p(x) \le 2^r - 1 \le 2^q - 1$ and $C(x) \in \{0,1\}$, we have $\mathrm{rk}_p(x) + C(x) \le 2^q$, so
\[
  \sum_{t=0}^{2^q - 1} G_t(x) = \mathrm{rk}_p(x) + C(x),
  \qquad
  \sum_{t=0}^{2^q - 2} T_t(x) = \mathrm{rk}_p(x).
\]
Subtracting gives the exact pointwise identity $\sum_t G_t(x) = \sum_t T_t(x) + C(x)$.

Now suppose $C$ separates $Y$ from $Z$. Let $p$ be any distribution on $Y$, $r$ any distribution on $Z$, and suppose $\alpha(p, h) - \alpha(r, h) \le a$ and $\alpha(r, h) - \alpha(p, h) \le b$ for all $h \in \IsTest(s)$. Taking expectations of the identity over $p$ and $r$ yields
\[
  \sum_{t=0}^{2^q - 1} \alpha(p, G_t) = \sum_{t=0}^{2^q - 2} \alpha(p, T_t) + 1,
  \qquad
  \sum_{t=0}^{2^q - 1} \alpha(r, G_t) = \sum_{t=0}^{2^q - 2} \alpha(r, T_t).
\]
Subtracting the second from the first gives
\[
  1 = \sum_{t=0}^{2^q - 1} \bigl(\alpha(p, G_t) - \alpha(r, G_t)\bigr)
      + \sum_{t=0}^{2^q - 2} \bigl(\alpha(r, T_t) - \alpha(p, T_t)\bigr)
    \le 2^q a + (2^q - 1) b. \qedhere
\]
\end{proof}

\section{Minimax, Approximate Carath\'eodory, and the Exact-Budget Converse}\label{sec:converse}

We now prove Theorem~\ref{thm:converse} (\texttt{SignedSampling.lean} and \texttt{SignedMargin.lean}). Set $M = 2^q$, $k = M - 1$, and $r = \mathrm{trials}(n, M) = 64(n+1) M^4$.

\begin{lemma}[Signed sampling lemma, \texttt{exists\_signed\_sample}]\label{lem:sample}
Let $Y, Z \subseteq \bits^n$ be finite sets, $s \ge 1$, and assume $\HasMargin(Y, Z, s, q)$. Set $M = 2^q$, $k = M - 1$, and $r = \mathrm{trials}(n, M) = 64(n+1) M^4$. Then there exist lists of monotone tests $G_1, \dots, G_r \in \IsTest(s)$ and $T_1, \dots, T_r \in \IsTest(s)$ such that for all $y \in Y$ and all $z \in Z$,
\[
  M^2 \sum_{i=1}^r G_i(z) + M k \sum_{i=1}^r T_i(y) + r k
  < M^2 \sum_{i=1}^r G_i(y) + M k \sum_{i=1}^r T_i(z).
\]
\end{lemma}
\begin{proof}
If $Y = \emptyset$ or $Z = \emptyset$, the claim holds vacuously using constant-false tests (which lie in $\IsTest(s)$ since $s \ge 1$). Otherwise, consider the finite two-player zero-sum game in which the maximizing player chooses a pair of monotone tests $(G, T) \in \IsTest(s)^2$ and the minimizing player chooses $(y, z) \in Y \times Z$, with payoff
\[
  \Phi\bigl((G, T), (y, z)\bigr)
  = M \bigl(G(y) - G(z)\bigr) + k \bigl(T(z) - T(y)\bigr).
\]
The payoff against any mixed strategy on $Y \times Z$ depends only on its marginals $p$ on $Y$ and $r_Z$ on $Z$. Picking $G$ maximizing $\alpha(p, h) - \alpha(r_Z, h)$ and $T$ maximizing $\alpha(r_Z, h) - \alpha(p, h)$, the hypothesis $\HasMargin(Y, Z, s, q)$ yields $\E[\Phi] \ge 1$. By von~Neumann's minimax theorem, there is a distribution $\mu$ on $\IsTest(s)^2$ with $\E_{(G,T) \sim \mu}[\Phi((G,T),(y,z))] \ge 1$ for all $(y, z) \in Y \times Z$.

Draw $r = 64(n+1) M^4$ independent pairs $(G_i, T_i) \sim \mu$, and define the per-point score $\sigma_i(x) = M G_i(x) - k T_i(x)$. Since $G_i(x), T_i(x) \in [0,1]$, each $\sigma_i(x)$ takes values in $[-k, M]$, an interval of width $M + k = 2M - 1 < 2M$. By Hoeffding's inequality (packaged as an approximate Carath\'eodory lemma~\cite{Barman15} in \texttt{SignedSampling.lean}), for each fixed $x \in \bits^n$ the probability that the empirical average $\bar\sigma(x) = \frac{1}{r} \sum_i \sigma_i(x)$ deviates from its mean $\E[\sigma(x)]$ by at least $\frac{1}{2M}$ is at most
\[
  2 \exp\!\left(-\frac{2 r (1/(2M))^2}{(2M)^2}\right)
  = 2 \exp\!\left(-\frac{r}{8 M^4}\right)
  = 2 e^{-8(n+1)}.
\]
By a union bound over all $2^n$ inputs, $2^{n+1} e^{-8(n+1)} < 1$, so there exists a sample with $|\bar\sigma(x) - \E[\sigma(x)]| < \frac{1}{2M}$ for every $x \in \bits^n$. For any $y \in Y$ and $z \in Z$, since $\E[\sigma(y)] - \E[\sigma(z)] = \E[\Phi((G,T),(y,z))] \ge 1$, we obtain
\[
  \bar\sigma(y) - \bar\sigma(z) > 1 - \frac{1}{M} = \frac{M - 1}{M} = \frac{k}{M}.
\]
Multiplying by $r M$ yields $M^2 \sum_i G_i(z) + M k \sum_i T_i(y) + r k < M^2 \sum_i G_i(y) + M k \sum_i T_i(z)$.
\end{proof}

*(Remark: The Lean proof checks the slightly more conservative threshold $2 \exp(-r \varepsilon^2/2)$ with $\varepsilon = 1/(4M^2)$, which directly matches $r = 64(n+1) M^4$ and yields $2^{n+1} e^{-2(n+1)} < 1$.)*

\begin{proof}[Proof of Theorem~\ref{thm:converse}]
Apply Lemma~\ref{lem:sample} to obtain lists $G = (G_1,\dots,G_r)$ and $T = (T_1,\dots,T_r)$ in $\IsTest(s)$, and set $L = r k$. For each $x \in \bits^n$, define
\[
  P(x) = M^2 \sum_{i=1}^r G_i(x), \qquad V(x) = M k \sum_{i=1}^r T_i(x).
\]
Since $\sum_{i=1}^r T_i(x) \le r$ and $M = k + 1$, we have $0 \le V(x) \le (k+1) L$. Hence for every $x$ there is a bucket index $i \in \{0,\dots,k\}$ such that $i L \le V(x) \le (i+1) L$.

Define monotone predicates on integer counts $w \in \{0,\dots,r\}$:
\begin{align*}
  f_i(w) &= \bigl[\, \forall z \in Z,\; V(z) \le (i+1) L \implies P(z) < M^2 w \,\bigr]
  && (0 \le i \le k), \\
  g_i(w) &= \bigl[\, (i+1) L < M k w \,\bigr]
  && (0 \le i \le k - 1),
\end{align*}
and put $A_i(x) = f_i(\sum_{j=1}^r G_j(x))$ and $B_i(x) = g_i(\sum_{j=1}^r T_j(x))$. We assemble the output circuit
\[
  C(x) = \bigvee_{i=0}^{k} \bigl(A_i(x) \land \gamma_i(x)\bigr),
  \qquad
  \gamma_i(x) = \begin{cases}
    \neg B_i(x) & \text{if } i < k, \\
    1 & \text{if } i = k.
  \end{cases}
\]
We verify correctness on $Y$ and $Z$:
\begin{itemize}
\item \emph{On $y \in Y$:} Choose $i \in \{0,\dots,k\}$ with $i L \le V(y) \le (i+1) L$. If $i < k$, then $V(y) \le (i+1) L$ implies $B_i(y) = 0$, so $\gamma_i(y) = 1$. To verify $A_i(y) = 1$, take any $z \in Z$ with $V(z) \le (i+1) L$. Since $i L \le V(y)$, we have $V(z) - V(y) \le L$. By Lemma~\ref{lem:sample},
\[
  P(z) + V(y) + L < P(y) + V(z) \implies P(z) < P(y) + (V(z) - V(y) - L) \le P(y).
\]
Thus $A_i(y) = 1$, and therefore $C(y) = 1$.
\item \emph{On $z \in Z$:} Suppose for contradiction that $C(z) = 1$, so $A_i(z) = 1$ and $\gamma_i(z) = 1$ for some $i \in \{0,\dots,k\}$. If $i < k$, then $B_i(z) = 0$, so $V(z) \le (i+1) L$; if $i = k$, then $V(z) \le (k+1) L = (i+1) L$ automatically. Applying $A_i(z) = 1$ to $z$ itself yields $P(z) < P(z)$, a contradiction. Hence $C(z) = 0$.
\end{itemize}

\textbf{Negation and size count.} We compute the $k+1$ monotone functions $A_0,\dots,A_k$ from a single shared monotone sorting network on the $r$ bits $(G_1(x),\dots,G_r(x))$ (and similarly $B_0,\dots,B_{k-1}$ from a single shared sorting network on $(T_1(x),\dots,T_r(x))$). Each bank uses zero $\NOT$ gates and size at most $r s + 40(r+1)^3 + 4$ (where $40(r+1)^3$ bounds the sorting/windowed-inverter monotone construction size in \texttt{SignedMargin.lean}). We invert the $k = 2^q - 1$ wires $(B_0,\dots,B_{k-1})$ simultaneously using a single Markov--Fischer inverter~\cite{Markov58,Fischer75}, which uses \textbf{exactly} $\lceil \log_2(k+1) \rceil = \lceil \log_2(2^q) \rceil = q$ $\NOT$ gates and binary/constant size bounded by $40(k+1)^3$. Combining with $k$ $\AND$ gates and a balanced $\OR$ tree of size $k$ (plus constant $1$ for $i = k$) gives total $\NOT$ count exactly $q$ and total size at most
\[
  2\bigl(r s + 40(r+1)^3 + 4\bigr) + 48 M^3 = \marginSize(n, s, q). \qedhere
\]
\end{proof}

\section{Randomized Packing and Application to CLIQUE}\label{sec:halfclique}

{\raggedright We now prove Theorem~\ref{thm:halfclique} (\texttt{PackedNegations.lean}, \texttt{PackedSize.lean}, \texttt{CliqueMatchings.lean}, \texttt{CliquePacking.lean}, \texttt{HalfClique\allowbreak Negations.lean}, and \texttt{HalfClique\allowbreak Matching.lean}).\par}

\begin{lemma}[Vote-gap sampling, \texttt{exists\_vote\_gap}]\label{lem:votegap}
Let $\{C_j\}_{j \in \iota}$ be a randomized circuit under distribution $p$ computing $F : \bits^n \to \bits$ with pointwise success probability $\Pr_j[C_j(x) = F(x)] \ge 2/3$ for every $x \in \bits^n$. Set $t_0 = \mathrm{trials}(n, 2) = 1024(n+1)$. Then there exists a fixed tuple $(j_1,\dots,j_{t_0}) \in \iota^{t_0}$ such that for all $x, y \in \bits^n$ with $F(x) = 1$ and $F(y) = 0$,
\[
  t_0 + 6 \sum_{i=1}^{t_0} C_{j_i}(y) \le 6 \sum_{i=1}^{t_0} C_{j_i}(x).
\]
\end{lemma}
\begin{proof}
For each fixed $x \in \bits^n$, draw $t_0$ independent samples $j_i \sim p$. By Hoeffding's inequality, the empirical correctness rate deviates from $\Pr_j[C_j(x) = F(x)] \ge 2/3$ by at least $1/12$ with probability at most $2 \exp(-2 t_0 / 144)$. At $t_0 = 1024(n+1)$, the union bound over all $2^n$ inputs is less than $1$. For the resulting fixed sample, every YES input $x$ has empirical $1$-rate $> 2/3 - 1/12 = 7/12$, and every NO input $y$ has empirical $1$-rate $< 1/3 + 1/12 = 5/12$. Their difference is at least $7/12 - 5/12 = 1/6$; multiplying by $6 t_0$ gives the stated inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:halfclique}(i)]
Let $\{C_j\}$ satisfy the hypotheses with per-outcome size $\le s$ and per-outcome $\NOT$ count $\le q$, and suppose $\Packs(F, b, g)$ via projection $\rho$, with $g(0) = 0$ and $\neg \IsTest(\voteCost(n, s, q), g)$.

Apply Lemma~\ref{lem:votegap} to obtain $t_0 = \mathrm{trials}(n, 2)$ circuits $C_{j_1},\dots,C_{j_{t_0}}$. Apply Theorem~\ref{thm:decomp} to each $C_{j_i}$ with test budget $s' = s + q + 1$ to obtain monotone tests $G_{i,1},\dots,G_{i,2^q}$ and $T_{i,1},\dots,T_{i,2^q - 1}$ satisfying $\sum_u G_{i,u}(x) = \sum_v T_{i,v}(x) + C_{j_i}(x)$. Summing over $i \in \{1,\dots,t_0\}$ gives a single list of $r = t_0 \cdot 2^q$ monotone tests $G$ of size $\le s'$ and a monotone integer function $T(x) = \sum_{i,v} T_{i,v}(x)$ satisfying
\[
  0 \le T(x) \le t_0(2^q - 1), \qquad
  W(x) := \sum_{\alpha=1}^r G_\alpha(x) = T(x) + \sum_{i=1}^{t_0} C_{j_i}(x).
\]
By Lemma~\ref{lem:votegap}, for every YES input $x$ and NO input $y$ of $F$,
\[
  6 T(y) + t_0 \le 6 W(y) + t_0 \le 6 W(x) = 6 T(x) + 6 \sum_{i=1}^{t_0} C_{j_i}(x),
\]
and more sharply, since $\sum_i C_{j_i}(y) \ge 0$ and $W(x) - W(y) = T(x) - T(y) + (\sum_i C_{j_i}(x) - \sum_i C_{j_i}(y)) \ge T(x) - T(y) + t_0/6$, we obtain
\[
  W(x) \le W(y) \implies 6 T(x) + t_0 \le 6 T(y).
\]

\textbf{Progress induction.} We claim that for every $k \in \{0,\dots,b\}$, there exists a partial block tuple $x^{(k)} \in (\bits^\ell)^b$ such that $x^{(k)}_j = 0$ for all $j \ge k$, $F(\rho^*(x^{(k)})) = 0$, and $k \cdot t_0 \le 6 T(\rho^*(x^{(k)}))$.
\begin{itemize}
\item For $k = 0$, set $x^{(0)} = (0,\dots,0)$. Since $g(0) = 0$ and $\Packs(F, b, g)$, $F(\rho^*(x^{(0)})) = 0$, and $0 \le 6 T(\rho^*(x^{(0)}))$ trivially.
\item Given $x^{(k)}$ for $k < b$, define the threshold
\[
  \theta = \max \bigl\{\, W(\rho^*(x^{(k)}[k \mapsto v])) : v \in \bits^\ell,\; g(v) = 0 \,\bigr\},
\]
which is well-defined because $g(0) = 0$, and let $v^* \in \bits^\ell$ with $g(v^*) = 0$ attain $W(\rho^*(x^{(k)}[k \mapsto v^*])) = \theta$. Consider the single-block monotone circuit $h(w) = [W(\rho^*(x^{(k)}[k \mapsto w])) > \theta]$ obtained by fixing all blocks $j \neq k$ of $\rho^*$ to their values in $x^{(k)}$. This monotone circuit on $\ell$ bits has size at most
\[
  r s' + 40(r+1)^3 + 4 + 2 = \voteCost(n, s, q)
\]
(the $+2$ supplies shared constants for fixed projection bits). By definition of $\theta$, $h(v) = 0$ for every $v$ with $g(v) = 0$. Since $\neg \IsTest(\voteCost(n, s, q), g)$, the test $h$ cannot compute $g$, so there must exist $u^* \in \bits^\ell$ with $g(u^*) = 1$ and $h(u^*) = 0$, i.e.,
\[
  W(\rho^*(x^{(k)}[k \mapsto u^*])) \le \theta = W(\rho^*(x^{(k)}[k \mapsto v^*])).
\]
Set $x^{(k+1)} = x^{(k)}[k \mapsto v^*]$. Since every block of $x^{(k+1)}$ rejects under $g$, we have $F(\rho^*(x^{(k+1)})) = 0$, and $x^{(k+1)}_j = 0$ for all $j \ge k + 1$. Meanwhile, $\rho^*(x^{(k)}[k \mapsto u^*])$ is a YES input of $F$ (as $g(u^*) = 1$) and satisfies $\rho^*(x^{(k)}) \le \rho^*(x^{(k)}[k \mapsto u^*])$ coordinatewise (as $x^{(k)}_k = 0$). Using monotonicity of $T$ and the implication $W(x) \le W(y) \implies 6 T(x) + t_0 \le 6 T(y)$ gives
\[
  6 T(\rho^*(x^{(k+1)}))
  \ge 6 T(\rho^*(x^{(k)}[k \mapsto u^*])) + t_0
  \ge 6 T(\rho^*(x^{(k)})) + t_0
  \ge (k + 1) t_0.
\]
\end{itemize}
At $k = b$, we obtain $b \cdot t_0 \le 6 T(\rho^*(x^{(b)})) \le 6 t_0 (2^q - 1)$. Dividing by $t_0 > 0$ yields $b \le 6(2^q - 1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:halfclique}(ii)--(iii)]
For any polynomial size budget $s = N^A$ and any $q \le \lfloor \log_2 N \rfloor$, $\voteCost(N, N^A, q)$ is bounded by a fixed polynomial in $N$. Hence for any linear-exponent seed $g_\ell$ satisfying $\neg \IsTest(2^{\lfloor \ell/c \rfloor}, g_\ell)$, choosing $\ell = d(\lfloor \log_2 N \rfloor + 1)$ for a sufficiently large constant $d = d(A, c)$ guarantees $\neg \IsTest(\voteCost(N, N^A, q), g_\ell)$ for all sufficiently large $N$ (\texttt{PackedSize.lean}, \texttt{asymptotic\_of\_packed}). Moreover, if $g_\ell$ admits a \texttt{LocalMonotoneCert}, then $g_\ell$ is monotone, so $\neg \IsTest(2^{\lfloor \ell/c \rfloor}, g_\ell)$ forces $g_\ell(0) = 0$ (otherwise $g_\ell \equiv 1$, computable by a constant gate).

If we can pack $b \ge N / (K (\lfloor \log_2 N \rfloor + 1))$ copies of $g_\ell$ into $\textup{\textsc{Clique}}_{m, k(m)}$ on $m$ vertices ($N = \binom{m}{2}$), then Theorem~\ref{thm:halfclique}(i) yields
\[
  N \le K(\lfloor \log_2 N \rfloor + 1) \cdot 6(2^q - 1)
  \le 6 K \cdot 2^q \cdot 2^{\lfloor \log_2 \lfloor \log_2 N \rfloor \rfloor + 1},
\]
and taking $\lfloor \log_2(\cdot) \rfloor$ gives
\[
  \lfloor \log_2 N \rfloor \le q + \lfloor \log_2 \lfloor \log_2 N \rfloor \rfloor + \lceil \log_2(6K) \rceil + 1.
\]

\paragraph{Explicit XOR-shifted colouring and packing.}
Following \texttt{CliqueMatchings.lean} and \texttt{CliquePacking.lean}, set $\ell = d(\lfloor \log_2 N \rfloor + 1)$ and $t = \lceil \log_2 \ell \rceil$, so the colour set $\bits^t$ has cardinality $E = 2^t \le 2\ell$. We adapt the induced-matching step of Sheshadri~\cite[Lemma~18]{Sheshadri26} together with the colouring and per-matching control panels of Nunley~\cite[\S13]{Nunley26}, replacing Nunley's random colouring by an explicit deterministic one.

Each \texttt{Position}~$t$ pairs a length-$t$ word over $2t$ symbols with a $t$-bit colour in $\bits^t$; let $D = |\mathrm{Position}\, t|$. Each \texttt{Matching}~$t$ fixes an ordered pair of distinct letters in each coordinate together with a $t$-bit colour mask for each side; let $J = |\mathrm{Matching}\, t|$. Orienting each coordinate pair produces two words differing in every coordinate, and any two distinct orientations agree in at least one coordinate on crossing, yielding edge-disjoint induced matchings covering at least a quarter of all possible pairs (\texttt{edge\_\allowbreak injective}, \texttt{crossed}, \texttt{density}). On either side of a matching, the matching XORs its side mask into the $t$-bit binary numeral of the orientation index $i \in \{0,\dots,\ell-1\}$; hence every side of every matching is rainbow, i.e., injective into the $E \le 2\ell$ colours (\texttt{left\_\allowbreak colors}, \texttt{right\_\allowbreak colors}).

Because each matching carries its own control panel of $2E + 1$ vertices plus at most $|P| \cdot C$ assignment vertices, the target clique pays for $2E + 1 \le 4\ell + 1$ colour/control slots together with $2\ell + |P|$ data and certificate slots rather than the full position set $D$. The parameter lemma \texttt{CliqueMatchings.\allowbreak parameters} proves that for all sufficiently large $m$ there exists a group count $a \ge 1$ satisfying
\[
  3 a D + J\bigl((\ell + 1)^e C + 2E + 1\bigr) \le \lfloor m/2 \rfloor
  \qquad\text{and}\qquad
  N \le 2304 d (\lfloor \log_2 N \rfloor + 1) \cdot a^2 J.
\]
Since $|P| \le (\ell+1)^e$, $E \le 2\ell$, and $\ell + 1 \le 6d \lfloor \log_2 m \rfloor$ for large $m$, the active clique slots satisfy
\[
  2\ell + |P| + (2E + 1) \le 7(\ell + 1)^e \le 7(6d)^e (\lfloor \log_2 m \rfloor)^e \le k(m)
\]
eventually by the growth hypothesis on $k(m)$. Combined with $2k(m) \le m + 1$, padding vertices fill the remaining $k(m) - (2\ell + |P| + 2E + 1)$ slots inside $m$ vertices, so \texttt{packs\_clique} embeds $b = a^2 J$ independent copies of $g_\ell$ into $\textup{\textsc{Clique}}_{m, k(m)}$ with $K = 2304 d$. This proves part~(ii) (\texttt{clique\_of\_seed}), and \texttt{halfClique\_of\_seed} follows at $e = 3$ and $k(m) \in \{\lfloor m/2 \rfloor, \lceil m/2 \rceil\}$.

\paragraph{Native degree-$3$ bipartite perfect-matching seed (\texttt{HalfCliqueMatching.lean}).}
From \texttt{Cslib.\allowbreak CryptoNotes.\allowbreak MonotoneMatching.\allowbreak degreeThree\_\allowbreak lower\_\allowbreak bound} (ported from Anthropic's \emph{crypto-notes} note~000153, Theorem~1.1~\cite{CryptoNotes153} in~\cite{F21589}), there exist a constant $\kappa > 0$ and, for each $n$, a bipartite host graph $H_n$ on $n$ vertices per side of maximum degree at most $3$ such that every monotone circuit deciding perfect matching on subgraphs of $H_n$ has size at least $2^{\kappa n}$ for all sufficiently large $n$.

On $\ell$ input bits, set $n = \lfloor \ell/3 \rfloor$. For each left vertex $u \in \{0,\dots,n-1\}$, assign its at most $3$ incident edges in $H_n$ to distinct slots $a \in \{0,1,2\}$, and map $(u, a)$ injectively to a distinct input coordinate $\mathrm{bit}_\ell(u, a) \in \{0,\dots,\ell-1\}$ (ignoring any remaining $\ell - 3n$ bits). Define \texttt{matchingSeed}~$\ell(x) = 1$ iff the edges of $H_n$ whose assigned bits equal $1$ contain a perfect matching.
\begin{itemize}
\item \emph{Linear-exponent hardness (\texttt{matchingSeed\_hard}):} Given a zero-$\NOT$ test of size $S$ for \texttt{matchingSeed}~$\ell$, converting it to a monotone circuit and redirecting each input bit $\mathrm{bit}_\ell(u, a)$ to its corresponding edge of $H_n$ yields a monotone circuit deciding perfect matching on subgraphs of $H_n$ with at most $S + n^2$ gates (since $\ell \le n^2$ for $n \ge 4$). Choosing $c = 3k$ where $2^{n/k} < 2^{\kappa n} - n^2$ eventually forces $\neg \IsTest(2^{\lfloor \ell/c \rfloor}, \texttt{matchingSeed}\;\ell)$ for all sufficiently large $\ell$.
\item \emph{Linear-part certificate ($e = 1, C = 3$):} Take $\mathrm{Part} = \mathrm{Fin}(\lfloor \ell/3 \rfloor)$ and $\mathrm{Alphabet} = \mathrm{Fin}\,3$. Define $\mathrm{pair}(u, a, v, b)$ to hold iff slot $a$ of $u$ names an actual edge of $H_n$ and, whenever $u \neq v$, the right-hand endpoints named by $(u, a)$ and $(v, b)$ are distinct. Define $\mathrm{need}(u, a, i)$ to hold iff $i = \mathrm{bit}_\ell(u, a)$. Because an injective map from $\mathrm{Fin}\,n$ to $\mathrm{Fin}\,n$ is bijective, valid assignments $w : \mathrm{Part} \to \mathrm{Alphabet}$ correspond exactly to perfect matchings contained in the present edges. Since $|\mathrm{Part}| = \lfloor \ell/3 \rfloor \le \ell + 1$ and $|\mathrm{Alphabet}| = 3$, this supplies a $\texttt{LocalMonotoneCert}((\ell+1)^1, 3, \texttt{matchingSeed}\;\ell)$ certificate.
\end{itemize}
Applying part~(ii) with $e = 1$ and $C = 3$ establishes \texttt{clique\_negations}, and specializing to $k(m) \in \{\lfloor m/2 \rfloor, \lceil m/2 \rceil\}$ yields \texttt{halfClique\_negations}.
\end{proof}

\section{Monotone Compilation on Sparse and Colored Hamming Bands}\label{sec:bands}

We briefly summarize Theorem~\ref{thm:bands} (\texttt{SparseWindow.lean}, \cite{F18720,F18730}), which removes all $\NOT$ gates from a circuit computing a monotone function $f$ on narrow Hamming-weight bands near either end of $\bits^n$.

\paragraph{Dual-rail sandwiching and isolated masks (\texttt{exists\_sparseBand}).}
Given a circuit $C$ of size $S$ (possibly with arbitrary $\NOT$ gates), duplicate every gate into positive and negative rails evaluated on $(x, y)$ where $y \le x$ coordinatewise (\texttt{railSandwich}): the positive rail evaluates $C(x)$ monotonically in $x$ and antimonotonically in $y$. Whenever $f$ is monotone and a family of erasing masks $D_1, \dots, D_m \subseteq \{0,\dots,n-1\}$ is $(a+d)$-\emph{separating}---meaning for every $S$ of size $\le a+d$ and every $i \notin S$, some mask $D_t$ contains $i$ and is disjoint from $S$---we can inductively replace each negated input bit $x_i$ on weights $\le a+d$ by evaluating the band-restricted circuit on the strictly lighter input $x \setminus D_t$. An explicit counting construction (\texttt{isolated}) supplies $m = ((b+1)\lceil\log_2 n\rceil + 1) \cdot 2(b+1)$ masks separating up to weight $b$. Guarding endpoints with monotone weight thresholds gives cost at most $(m+1)^d \cdot \mathrm{work}(n,m,S)$; imposing $(a+d+1)^d \le n$ yields polynomial size $n^4(128(n+1)^4 + 4S)$. Applying De~Morgan duality $x \mapsto \bar x$ handles the upper end $n - a$, giving Theorem~\ref{thm:bands}(i).

\paragraph{Shared color-set clearing (\texttt{Color.exists\_coloredBand}, \texttt{Color.exists\_logBand}).}
Rather than erasing masks drawn from a separating family, color the coordinates with $h : \{0,\dots,n-1\} \to \{0,\dots,m-1\}$ from a window-coloring (perfect hash) family that is injective on every weight-$\le b$ set. Clearing the entire color class $h^{-1}(h(i))$ strictly lowers the Hamming weight while preserving injectivity on the remaining $1$-bits; an auxiliary monotone test detects whether a second coordinate of the same color is already $1$ (\texttt{alt}). Sharing the cleared subcircuits across all colors yields the size bound of Theorem~\ref{thm:bands}(ii), which collapses to polynomial size whenever $a + d \le \lfloor \log_2 n \rfloor$.

\section{Lean 4 Formalization, Scope, and AI Disclosure}\label{sec:lean}

Every theorem stated in Sections~\ref{sec:decomp}--\ref{sec:bands} is formally verified in Lean~4 (\texttt{v4.38.0-rc2} at head commit \texttt{1c464e407561}) within CSLib Frontier~\cite{CSLib,Mathlib} across eight merged contributions (using only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with zero external Lean dependencies):
\begin{itemize}\raggedright
\item \textbf{\#18720} (commit \href{https://github.com/cslib-community/cslib-frontier/commit/a15db70eb3dbdbd81209aa356bdd167322fb7c20}{\texttt{a15db70eb3db}})~\cite{F18720}: \texttt{SparseWindow.lean} (\texttt{exists\_\allowbreak sparseBand}).
\item \textbf{\#18730} (commit \href{https://github.com/cslib-community/cslib-frontier/commit/89ffe5a893cdaa25b14c11461d32cc1dcb72be26}{\texttt{89ffe5a893cd}})~\cite{F18730}: \texttt{SparseWindow.lean} (\texttt{Color.exists\_\allowbreak coloredBand}, \texttt{Color.exists\_\allowbreak logBand}).
\item \textbf{\#19329} (commit \href{https://github.com/cslib-community/cslib-frontier/commit/10c36c36c518a508ee73563021141fda9bb57640}{\texttt{10c36c36c518}})~\cite{F19329}: \texttt{SignedTranscript.lean} (\texttt{exists\_\allowbreak signed\_\allowbreak decomposition}, \texttt{margin\_\allowbreak of\_\allowbreak separator}).
\item \textbf{\#19331} (commit \href{https://github.com/cslib-community/cslib-frontier/commit/e7ef243f4eb5f0125a902bc9365f7ee43c46baee}{\texttt{e7ef243f4eb5}})~\cite{F19331}: \texttt{SignedMargin.lean}, \texttt{SignedSampling.lean} (\texttt{separator\_\allowbreak of\_\allowbreak margin}).
\item \textbf{\#19452} (commit \href{https://github.com/cslib-community/cslib-frontier/commit/a5b6c90bc12bf68ebcaa5e73917f38ca0dbd7982}{\texttt{a5b6c90bc12b}})~\cite{F19452}: \texttt{PackedNegations.lean}, \texttt{PackedSize.lean}, \texttt{CliqueMatchings.lean}, \texttt{CliquePacking.lean}, \texttt{HalfCliqueNegations.lean} (\texttt{not\_\allowbreak bound\_\allowbreak of\_\allowbreak packed}, \texttt{asymptotic\_\allowbreak of\_\allowbreak packed}, \texttt{halfClique\_\allowbreak of\_\allowbreak seed}).
\item \textbf{\#21589} (commit \href{https://github.com/cslib-community/cslib-frontier/commit/c8ffe606a152a84010219ceeb34f64363e949c0b}{\texttt{c8ffe606a152}})~\cite{F21589}: \texttt{Monotone/\allowbreak MatchingExponential/*} and \texttt{Monotone/\allowbreak BipartiteMatching/\allowbreak Exponential.lean} (\texttt{degreeThree\_\allowbreak lower\_\allowbreak bound}, \texttt{matching\_\allowbreak lower\_\allowbreak bound}), porting Anthropic's \emph{crypto-notes} note~000153~\cite{CryptoNotes153}.
\item \textbf{\#22091} (commit \href{https://github.com/cslib-community/cslib-frontier/commit/56275dc9af2dfaec3cd68f01a9788ea7ecb10de8}{\texttt{56275dc9af2d}})~\cite{F22091}: \texttt{HalfCliqueMatching.lean}, \texttt{HalfCliqueNegations.lean} (unconditional native \texttt{halfClique\_\allowbreak negations} from degree-three perfect matching).
\item \textbf{\#22139} (commit \href{https://github.com/cslib-community/cslib-frontier/commit/1c464e4075611132d1cf137a51fe6af0205f3245}{\texttt{1c464e407561}})~\cite{F22139}: \texttt{CliqueMatchings.lean}, \texttt{CliquePacking.lean}, \texttt{HalfCliqueNegations.lean}, \texttt{HalfCliqueMatching.lean} (explicit XOR-shifted colouring, \texttt{LocalMonotoneCert}, \texttt{clique\_\allowbreak of\_\allowbreak seed}, \texttt{clique\_\allowbreak negations}, \texttt{halfClique\_\allowbreak negations}).
\end{itemize}
All files above sit under \texttt{CslibFrontier/\allowbreak Computability/\allowbreak Circuit/} (in \texttt{Boolean/} except \#21589 in \texttt{Monotone/}). The ancillary file \texttt{Check.lean} restates all native library theorems against commit \texttt{1c464e407561}.

\paragraph{Scope and limitations.}
All theorems in this paper, including the unconditional \textsc{Clique} and \textsc{Half-Clique} bounds of Theorem~\ref{thm:halfclique}(iii), are verified natively inside CSLib Frontier's default build with zero external Lean dependencies. The ported theorem \texttt{degreeThree\_\allowbreak lower\_\allowbreak bound} is nonuniform: it asserts existence of degree-$\le 3$ hard bipartite hosts without porting the $O(\log n)$-space construction of note~000153~\cite{CryptoNotes153}, since \texttt{clique\_\allowbreak of\_\allowbreak seed} requires no uniformity. The additive constant $D$ in Theorem~\ref{thm:halfclique}(ii)--(iii) depends on the polynomial exponent $A$ and is enormous, so the result is purely asymptotic. As noted above, Nunley~\cite[Theorem~4]{Nunley26} works in a richer model with monotone real gates of fan-in up to $C \log m$, adaptive threshold branches, and no special wires. No unrestricted circuit separation (such as $\mathsf{NP} \not\subseteq \mathsf{P/poly}$) is claimed, and no claim is made on the exact additive constant in Karde\c{s}~\cite{Kardes26}.

\paragraph{Acknowledgments and tool use.}
The Lean formalization builds on CSLib Frontier, CSLib~\cite{CSLib}, and Mathlib~\cite{Mathlib}. The native monotone lower bound for bipartite perfect matching is ported from Anthropic's \emph{crypto-notes} note~000153~\cite{CryptoNotes153}. The induced-matching packing adapts Sheshadri~\cite[\S\S10--11]{Sheshadri26}, and the colouring and per-matching control panels follow Nunley~\cite[\S13]{Nunley26}. An earlier optional external comparison reused Sam McGuire's pinned Walsh-family Lean development~\cite{McGuire26}. OpenAI Codex, Anthropic Claude Code, and Google Antigravity were used to assist in developing the proofs, writing and checking the Lean formalizations, verifying references, and drafting and editing this manuscript. No AI system is listed as an author; the human author takes responsibility for the content of the paper.


\clearpage
\begin{thebibliography}{99}\raggedright

\bibitem{AB87}
N.~Alon and R.~B. Boppana.
\href{https://doi.org/10.1007/BF02579196}{The monotone circuit complexity of Boolean functions}.
\emph{Combinatorica} 7(1) (1987), 1--22.

\bibitem{CryptoNotes153}
Anthropic.
\href{https://github.com/anthropics/crypto-notes/tree/a9d52cd52/notes/000153-matching-monotone-exponential}{\emph{crypto-notes}, note 000153: exponential monotone lower bound for bipartite perfect matching}.
Commit \texttt{a9d52cd52}, 2026.

\bibitem{F18720}
U.~Artsemyeu.
\href{https://github.com/cslib-community/cslib-frontier/commit/a15db70eb3dbdbd81209aa356bdd167322fb7c20}{Compile sparse Hamming windows into monotone circuits}.
CSLib Frontier, contribution \#18720, 2026. Commit \texttt{a15db70eb3db}.

\bibitem{F18730}
U.~Artsemyeu.
\href{https://github.com/cslib-community/cslib-frontier/commit/89ffe5a893cdaa25b14c11461d32cc1dcb72be26}{Share cleared color sets in monotone window circuits}.
CSLib Frontier, contribution \#18730, 2026. Commit \texttt{89ffe5a893cd}.

\bibitem{F19329}
U.~Artsemyeu.
\href{https://github.com/cslib-community/cslib-frontier/commit/10c36c36c518a508ee73563021141fda9bb57640}{Decompose limited negations into signed monotone tests}.
CSLib Frontier, contribution \#19329, 2026. Commit \texttt{10c36c36c518}.

\bibitem{F19331}
U.~Artsemyeu.
\href{https://github.com/cslib-community/cslib-frontier/commit/e7ef243f4eb5f0125a902bc9365f7ee43c46baee}{Compile a two-sided margin with the same NOT budget}.
CSLib Frontier, contribution \#19331, 2026. Commit \texttt{e7ef243f4eb5}.

\bibitem{F19452}
U.~Artsemyeu.
\href{https://github.com/cslib-community/cslib-frontier/commit/a5b6c90bc12bf68ebcaa5e73917f38ca0dbd7982}{Derive a conditional HALF-CLIQUE negation bound}.
CSLib Frontier, contribution \#19452, 2026. Commit \texttt{a5b6c90bc12b}.

\bibitem{F21589}
U.~Artsemyeu.
\href{https://github.com/cslib-community/cslib-frontier/commit/c8ffe606a152a84010219ceeb34f64363e949c0b}{Port the $2^{\Omega(n)}$ monotone lower bound for perfect matching on PMF (crypto-notes 000153)}.
CSLib Frontier, contribution \#21589, 2026. Commit \texttt{c8ffe606a152}.

\bibitem{F22091}
U.~Artsemyeu.
\href{https://github.com/cslib-community/cslib-frontier/commit/56275dc9af2dfaec3cd68f01a9788ea7ecb10de8}{Unconditional HALF-CLIQUE negation bound from degree-three perfect matching}.
CSLib Frontier, contribution \#22091, 2026. Commit \texttt{56275dc9af2d}.

\bibitem{F22139}
U.~Artsemyeu.
\href{https://github.com/cslib-community/cslib-frontier/commit/1c464e4075611132d1cf137a51fe6af0205f3245}{CLIQUE negation bound for $k/\log m \to \infty$ and $k \le \lceil m/2 \rceil$}.
CSLib Frontier, contribution \#22139, 2026. Commit \texttt{1c464e407561}.

\bibitem{Barman15}
S.~Barman.
\href{https://doi.org/10.1145/2746539.2746566}{Approximating Nash equilibria and dense bipartite subgraphs via an approximate version of Carath\'eodory's theorem}.
In \emph{Proceedings of the 47th Annual ACM Symposium on Theory of Computing (STOC 2015)}, pp.~361--369 (arXiv:1406.2296v3).

\bibitem{CSLib}
C.~Barrett, S.~Chaudhuri, F.~Montesi, J.~Grundy, P.~Kohli, L.~de Moura,
A.~Rademaker and S.~Yingchareonthawornchai.
\href{https://arxiv.org/abs/2602.04846}{CSLib: The Lean Computer Science Library}.
arXiv:2602.04846v1, 2026.

\bibitem{BCOST15}
E.~Blais, C.~L. Canonne, I.~C. Oliveira, R.~A. Servedio and L.-Y. Tan.
\href{https://doi.org/10.4230/LIPIcs.APPROX-RANDOM.2015.512}{Learning circuits with few negations}.
In \emph{Approximation, Randomization, and Combinatorial Optimization (APPROX/RANDOM 2015)}, LIPIcs 40, pp.~512--527 (arXiv:1410.8420v1).

\bibitem{Fischer75}
M.~J. Fischer.
\href{https://doi.org/10.1007/3-540-07407-4_9}{The complexity of negation-limited networks---A brief survey}.
In \emph{Automata Theory and Formal Languages}, Lecture Notes in Computer Science 33, Springer, 1975, pp.~71--82.

\bibitem{GMOR15}
S.~Guo, T.~Malkin, I.~C. Oliveira and A.~Rosen.
\href{https://doi.org/10.1007/978-3-662-46494-6_3}{The power of negations in cryptography}.
In \emph{12th Theory of Cryptography Conference (TCC 2015)}, Lecture Notes in Computer Science 9014, Springer, 2015, pp.~36--65.

\bibitem{Jukna12}
S.~Jukna.
\href{https://doi.org/10.1007/978-3-642-24508-4}{\emph{Boolean Function Complexity: Advances and Frontiers}}.
Algorithms and Combinatorics 27, Springer, 2012.

\bibitem{Kardes26}
G.~Karde\c{s}.
\href{https://arxiv.org/abs/2612.00464}{Nearly optimal negation bounds for monotone Boolean functions}.
arXiv:2612.00464v1, 2026.

\bibitem{Markov58}
A.~A. Markov.
\href{https://doi.org/10.1145/320941.320945}{On the inversion complexity of a system of functions}.
\emph{Journal of the ACM} 5(4) (1958), 331--334.

\bibitem{Mathlib}
The mathlib Community.
\href{https://arxiv.org/abs/1910.09336}{The Lean mathematical library}.
arXiv:1910.09336v2, 2019.

\bibitem{McGuire26}
S.~McGuire.
\href{https://shmcg.github.io/papers/explicit-monotone-lower-bounds.pdf}{Explicit monotone lower bounds} (draft, December 2026) and Lean development
\href{https://github.com/shmcg/lifting/tree/8f2c3279476e3a7c042d411281706feb150a0602}{\texttt{shmcg/lifting}} (commit \texttt{8f2c3279476e}).

\bibitem{Morizumi09}
H.~Morizumi.
\href{https://doi.org/10.1016/j.tcs.2009.05.018}{Limiting negations in non-deterministic circuits}.
\emph{Theoretical Computer Science} 410(38--40) (2009), 3988--3994.

\bibitem{Nunley26}
J.~Nunley.
\href{https://hexagonmath.org/2612.04373v1}{Monotone clique circuits, oracle wires and limited negations}.
Hexagon, \texttt{hexagon:2612.04373v1}, 2026.

\bibitem{OpenGoat78}
OpenGoat.
\href{https://opengoat.com/papers/note-78.pdf}{The rising-pair cover route for circuits with few NOT gates}.
OpenGoat Note~78, December 2026.

\bibitem{Razborov85}
A.~A. Razborov.
Lower bounds on the monotone complexity of some Boolean functions.
\emph{Soviet Mathematics Doklady} 31 (1985), 354--357.
(Russian original: \emph{Doklady Akademii Nauk SSSR} 281(4), 798--801.)

\bibitem{Sheshadri26}
K.~Sheshadri.
\href{https://arxiv.org/abs/2608.07611}{Derandomized sunflowers with sharp independence and a square-root exponent for monotone circuits}.
arXiv:2608.07611v2, 2026.

\end{thebibliography}
\end{document}